\DocumentMetadata{lang=en-US,tagging=on}
\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,booktabs,xcolor,microtype,etoolbox}
\usepackage[letterpaper,hmargin=1.02in,top=.92in,bottom=1.01in,footskip=.50in]{geometry}
\definecolor{navy}{HTML}{153E63}
\definecolor{ink}{HTML}{000000}
\definecolor{rust}{HTML}{A73920}
\definecolor{grid}{HTML}{BCCBCD}
\usepackage{hyperref}
\tagpdfsetup{role/new-attribute={enumerate}{/O /List /ListNumbering /Decimal}}

\hypersetup{pdftitle={Five nights or eight? A finite adaptivity gap for predicting a moving point},
pdfauthor={Chris Hadad},pdfsubject={Preprint on finite statistical decision theory},
pdfkeywords={controlled sensing, composite testing, orbit prediction, adaptive design},
colorlinks=true,linkcolor=navy,urlcolor=navy,citecolor=navy,bookmarksnumbered=true}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\E}{\mathbb{E}}
\newcommand{\pr}{\mathbb{P}}
\newcommand{\head}[1]{\par\addvspace{6pt}\noindent\textbf{#1}\enspace\ignorespaces}
\newcommand{\lemmahead}[2]{\par\addvspace{7pt}\noindent\textbf{Lemma #1} (#2).\enspace\ignorespaces}
\newcommand{\arxiv}[2]{\href{https://arxiv.org/abs/#1}{#2}. arXiv:#1}
\newcommand{\paperrepo}{\href{https://github.com/chris-hadad/gaia-hidden-lenses/tree/moving-objects/paper}{paper and executable checks}}
\renewcommand{\footnoterule}{\kern-3pt\hrule width .3\columnwidth height .45pt\kern2.55pt}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{0pt}{-11bp plus -2pt minus -1pt}{4bp}{\normalfont\fontsize{14.2bp}{18bp}\selectfont\bfseries}}
\renewcommand\@seccntformat[1]{\csname the#1\endcsname\hspace{.32em}}
\makeatother
\begin{document}
\fontsize{11bp}{14.11bp}\selectfont
\pdfbookmark[1]{Five nights or eight?}{title}
\begingroup
\centering
{\fontsize{18.5bp}{23.79bp}\selectfont\bfseries
Five nights or eight? A finite adaptivity gap\\
for predicting a moving point\par}
\vspace{11bp}
{\fontsize{13bp}{16bp}\selectfont Chris Hadad\footnote{OpenAI Codex
developed the mathematics, software and manuscript under Chris Hadad's
direction. This preprint awaits outside review and may be revised. See
\hyperref[sec:review]{Contributions and review}.}\par}
\vspace{4bp}
22 December 2026\par
\endgroup

\vspace{3bp}
\begingroup
\leftskip=16.5bp
\rightskip=16.5bp
\fontsize{10.2bp}{13.09bp}\selectfont
\noindent\textbf{Abstract.}
Three possible orbits lead to two places next year. One rival resembles
the reference in mid-season, the other near the ends. We give a Gaussian
image experiment in which reading five of 43 archived nights suffices to
predict the destination if each choice may use earlier readings. Choosing
all dates in advance takes eight nights, even with randomization. Both
numbers are minimal at 1\% false alarms and 80\% power against each rival.
They remain minimal when the source can be arbitrarily brighter on every
night at fixed noise. The key is to round two scores with one random
number, then bound the chance of success in a different pair of coordinates
for each truth. The proof combines a sorting bound, a relaxation of
adaptive testing and finite computations with explicit errors.\par
\endgroup

\medskip
{\centering
\begingroup\rmfamily\fontsize{9}{10}\selectfont\setlength{\unitlength}{1pt}%
\def\markA{\makebox(0,0){\rule{4.8pt}{1.45pt}}\makebox(0,0){\rule{1.45pt}{4.8pt}}}%
\begin{picture}[alt={Separation from the reference by night. Crosses show A, squares show B. A peaks on day minus 56 and nearly vanishes in the middle. B peaks near day 2 and is weak at both ends. Four dark ticks in each region mark the eight fixed readings.}](426,170)
\put(25,158){\makebox(0,0)[l]{\bfseries Distance from the reference image in noise units}}
\put(326,158){\color{navy}\markA}\put(332,158){\makebox(0,0)[l]{Orbit A}}
\put(380,158){\color{rust}\makebox(0,0){\rule{3.7pt}{3.7pt}}}\put(386,158){\makebox(0,0)[l]{Orbit B}}
\put(25,42){\color{grid}\rule{390pt}{.45pt}}\put(18,42){\makebox(0,0)[r]{0}}
\put(25,67){\color{grid}\rule{390pt}{.45pt}}\put(18,67){\makebox(0,0)[r]{0.5}}
\put(25,92){\color{grid}\rule{390pt}{.45pt}}\put(18,92){\makebox(0,0)[r]{1}}
\put(25,117){\color{grid}\rule{390pt}{.45pt}}\put(18,117){\makebox(0,0)[r]{1.5}}
\put(25,142){\color{grid}\rule{390pt}{.45pt}}\put(18,142){\makebox(0,0)[r]{2}}
\put(25,19){\makebox(0,0){\(-60\)}}
\put(90,19){\makebox(0,0){\(-40\)}}
\put(155,19){\makebox(0,0){\(-20\)}}
\put(220,19){\makebox(0,0){\(0\)}}
\put(285,19){\makebox(0,0){\(20\)}}
\put(350,19){\makebox(0,0){\(40\)}}
\put(415,19){\makebox(0,0){\(60\)}}
\put(38,135.5182){\color{navy}\markA}
\put(38,56.1734){\color{rust}\makebox(0,0){\rule{3.5pt}{3.5pt}}}
\put(37,29){\color{ink}\rule{2pt}{9pt}}
\put(44.5,131.5053){\color{navy}\markA}
\put(44.5,51.7916){\color{rust}\makebox(0,0){\rule{3.5pt}{3.5pt}}}
\put(43.5,29){\color{ink}\rule{2pt}{9pt}}
\put(51,127.3187){\color{navy}\markA}
\put(51,50.1382){\color{rust}\makebox(0,0){\rule{3.5pt}{3.5pt}}}
\put(50,29){\color{ink}\rule{2pt}{9pt}}
\put(64,118.3326){\color{navy}\markA}
\put(64,57.3741){\color{rust}\makebox(0,0){\rule{3.5pt}{3.5pt}}}
\put(63,29){\color{ink}\rule{2pt}{9pt}}
\put(70.5,113.8976){\color{navy}\markA}
\put(70.5,62.5841){\color{rust}\makebox(0,0){\rule{3.5pt}{3.5pt}}}
\put(69.5,34){\color{grid}\rule{2pt}{4pt}}
\put(77,109.4710){\color{navy}\markA}
\put(77,67.9801){\color{rust}\makebox(0,0){\rule{3.5pt}{3.5pt}}}
\put(76,34){\color{grid}\rule{2pt}{4pt}}
\put(83.5,104.8972){\color{navy}\markA}
\put(83.5,73.4732){\color{rust}\makebox(0,0){\rule{3.5pt}{3.5pt}}}
\put(82.5,34){\color{grid}\rule{2pt}{4pt}}
\put(96.5,95.7215){\color{navy}\markA}
\put(96.5,83.9388){\color{rust}\makebox(0,0){\rule{3.5pt}{3.5pt}}}
\put(95.5,34){\color{grid}\rule{2pt}{4pt}}
\put(103,91.1341){\color{navy}\markA}
\put(103,88.9564){\color{rust}\makebox(0,0){\rule{3.5pt}{3.5pt}}}
\put(102,34){\color{grid}\rule{2pt}{4pt}}
\put(109.5,86.7588){\color{navy}\markA}
\put(109.5,93.3924){\color{rust}\makebox(0,0){\rule{3.5pt}{3.5pt}}}
\put(108.5,34){\color{grid}\rule{2pt}{4pt}}
\put(116,82.3223){\color{navy}\markA}
\put(116,98.1463){\color{rust}\makebox(0,0){\rule{3.5pt}{3.5pt}}}
\put(115,34){\color{grid}\rule{2pt}{4pt}}
\put(129,74.2665){\color{navy}\markA}
\put(129,105.8746){\color{rust}\makebox(0,0){\rule{3.5pt}{3.5pt}}}
\put(128,34){\color{grid}\rule{2pt}{4pt}}
\put(135.5,70.2125){\color{navy}\markA}
\put(135.5,109.7087){\color{rust}\makebox(0,0){\rule{3.5pt}{3.5pt}}}
\put(134.5,34){\color{grid}\rule{2pt}{4pt}}
\put(142,66.5792){\color{navy}\markA}
\put(142,113.0461){\color{rust}\makebox(0,0){\rule{3.5pt}{3.5pt}}}
\put(141,34){\color{grid}\rule{2pt}{4pt}}
\put(148.5,63.3073){\color{navy}\markA}
\put(148.5,116.0209){\color{rust}\makebox(0,0){\rule{3.5pt}{3.5pt}}}
\put(147.5,34){\color{grid}\rule{2pt}{4pt}}
\put(161.5,57.1609){\color{navy}\markA}
\put(161.5,121.1006){\color{rust}\makebox(0,0){\rule{3.5pt}{3.5pt}}}
\put(160.5,34){\color{grid}\rule{2pt}{4pt}}
\put(200.5,45.0560){\color{navy}\markA}
\put(200.5,130.5247){\color{rust}\makebox(0,0){\rule{3.5pt}{3.5pt}}}
\put(199.5,34){\color{grid}\rule{2pt}{4pt}}
\put(207,44.0668){\color{navy}\markA}
\put(207,131.2585){\color{rust}\makebox(0,0){\rule{3.5pt}{3.5pt}}}
\put(206,34){\color{grid}\rule{2pt}{4pt}}
\put(213.5,43.4528){\color{navy}\markA}
\put(213.5,131.8637){\color{rust}\makebox(0,0){\rule{3.5pt}{3.5pt}}}
\put(212.5,29){\color{ink}\rule{2pt}{9pt}}
\put(226.5,43.1441){\color{navy}\markA}
\put(226.5,132.1281){\color{rust}\makebox(0,0){\rule{3.5pt}{3.5pt}}}
\put(225.5,29){\color{ink}\rule{2pt}{9pt}}
\put(233,43.2172){\color{navy}\markA}
\put(233,131.9514){\color{rust}\makebox(0,0){\rule{3.5pt}{3.5pt}}}
\put(232,29){\color{ink}\rule{2pt}{9pt}}
\put(239.5,43.3973){\color{navy}\markA}
\put(239.5,131.3415){\color{rust}\makebox(0,0){\rule{3.5pt}{3.5pt}}}
\put(238.5,29){\color{ink}\rule{2pt}{9pt}}
\put(246,43.8046){\color{navy}\markA}
\put(246,130.6508){\color{rust}\makebox(0,0){\rule{3.5pt}{3.5pt}}}
\put(245,34){\color{grid}\rule{2pt}{4pt}}
\put(259,45.4731){\color{navy}\markA}
\put(259,128.5741){\color{rust}\makebox(0,0){\rule{3.5pt}{3.5pt}}}
\put(258,34){\color{grid}\rule{2pt}{4pt}}
\put(265.5,46.7499){\color{navy}\markA}
\put(265.5,127.1799){\color{rust}\makebox(0,0){\rule{3.5pt}{3.5pt}}}
\put(264.5,34){\color{grid}\rule{2pt}{4pt}}
\put(272,48.2666){\color{navy}\markA}
\put(272,125.7011){\color{rust}\makebox(0,0){\rule{3.5pt}{3.5pt}}}
\put(271,34){\color{grid}\rule{2pt}{4pt}}
\put(278.5,50.0662){\color{navy}\markA}
\put(278.5,123.5641){\color{rust}\makebox(0,0){\rule{3.5pt}{3.5pt}}}
\put(277.5,34){\color{grid}\rule{2pt}{4pt}}
\put(291.5,54.2305){\color{navy}\markA}
\put(291.5,119.1001){\color{rust}\makebox(0,0){\rule{3.5pt}{3.5pt}}}
\put(290.5,34){\color{grid}\rule{2pt}{4pt}}
\put(298,56.6816){\color{navy}\markA}
\put(298,116.4336){\color{rust}\makebox(0,0){\rule{3.5pt}{3.5pt}}}
\put(297,34){\color{grid}\rule{2pt}{4pt}}
\put(304.5,59.2431){\color{navy}\markA}
\put(304.5,113.3611){\color{rust}\makebox(0,0){\rule{3.5pt}{3.5pt}}}
\put(303.5,34){\color{grid}\rule{2pt}{4pt}}
\put(311,62.0905){\color{navy}\markA}
\put(311,110.0743){\color{rust}\makebox(0,0){\rule{3.5pt}{3.5pt}}}
\put(310,34){\color{grid}\rule{2pt}{4pt}}
\put(324,68.0755){\color{navy}\markA}
\put(324,102.6158){\color{rust}\makebox(0,0){\rule{3.5pt}{3.5pt}}}
\put(323,34){\color{grid}\rule{2pt}{4pt}}
\put(330.5,71.0879){\color{navy}\markA}
\put(330.5,98.7401){\color{rust}\makebox(0,0){\rule{3.5pt}{3.5pt}}}
\put(329.5,34){\color{grid}\rule{2pt}{4pt}}
\put(337,74.4079){\color{navy}\markA}
\put(337,94.4244){\color{rust}\makebox(0,0){\rule{3.5pt}{3.5pt}}}
\put(336,34){\color{grid}\rule{2pt}{4pt}}
\put(343.5,77.8249){\color{navy}\markA}
\put(343.5,89.6808){\color{rust}\makebox(0,0){\rule{3.5pt}{3.5pt}}}
\put(342.5,34){\color{grid}\rule{2pt}{4pt}}
\put(356.5,84.6746){\color{navy}\markA}
\put(356.5,79.9511){\color{rust}\makebox(0,0){\rule{3.5pt}{3.5pt}}}
\put(355.5,34){\color{grid}\rule{2pt}{4pt}}
\put(363,88.0771){\color{navy}\markA}
\put(363,74.8929){\color{rust}\makebox(0,0){\rule{3.5pt}{3.5pt}}}
\put(362,34){\color{grid}\rule{2pt}{4pt}}
\put(369.5,91.2149){\color{navy}\markA}
\put(369.5,69.9154){\color{rust}\makebox(0,0){\rule{3.5pt}{3.5pt}}}
\put(368.5,34){\color{grid}\rule{2pt}{4pt}}
\put(376,94.8434){\color{navy}\markA}
\put(376,64.6596){\color{rust}\makebox(0,0){\rule{3.5pt}{3.5pt}}}
\put(375,34){\color{grid}\rule{2pt}{4pt}}
\put(389,101.4871){\color{navy}\markA}
\put(389,55.6374){\color{rust}\makebox(0,0){\rule{3.5pt}{3.5pt}}}
\put(388,34){\color{grid}\rule{2pt}{4pt}}
\put(395.5,104.5139){\color{navy}\markA}
\put(395.5,53.1001){\color{rust}\makebox(0,0){\rule{3.5pt}{3.5pt}}}
\put(394.5,34){\color{grid}\rule{2pt}{4pt}}
\put(402,107.6043){\color{navy}\markA}
\put(402,53.4933){\color{rust}\makebox(0,0){\rule{3.5pt}{3.5pt}}}
\put(401,34){\color{grid}\rule{2pt}{4pt}}
\put(408.5,110.7892){\color{navy}\markA}
\put(408.5,56.5466){\color{rust}\makebox(0,0){\rule{3.5pt}{3.5pt}}}
\put(407.5,34){\color{grid}\rule{2pt}{4pt}}
\put(220,4){\makebox(0,0){Day relative to the reference epoch}}
\end{picture}\endgroup%
\par}
{\fontsize{10bp}{12.8bp}\selectfont\noindent Figure 1. Each mark compares one alternative with the
reference at the stipulated brightness. A large distance makes that rival
easier to see. Dark ticks indicate a working fixed calendar. Empty intervals
contain no available readings.\par}
\medskip

\noindent\textbf{Theorem 1.}
In the experiment of Section~\ref{sec:model} and Appendix~\ref{app:orbits},
the minimum hard budgets are five adaptive and eight fixed readings.
This holds both for exact light levels and for a known lower limit on
each night's flux. Power below means the infimum over the rivals and
allowed fluxes. The upper bounds use just the floor cases.
\par\addvspace{6bp}\begingroup
\tagpdfsetup{table/header-rows={1}}
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrll@{}}
\toprule
Design & Nights & False alarms & Worst-case power\\
\midrule
Any fixed mixture & 7 & At most .01 required & At most .79025\\
Two fixed projections & 8 & Below .00950 & Above .8229\\
Any adaptive policy & 4 & At most .01 required & Below .780\\
Shared random rounding & 5 & Below .00989 & Above .80140\\
\bottomrule
\end{tabular*}
\par\endgroup\addvspace{8bp}
\noindent The three paths are given, the images are synthetic and every night
costs one. Identifying a real target, estimating the background and acquiring
images in chronological order are separate problems.

\section{Two answers from three trajectories}\label{sec:model}

Each night in the menu supplies a registered array of independent
unit-variance Gaussian pixels. Different nights are independent.
The possible means are the three vectors $m_0,m_A,m_B$ for that night.
Each includes motion during the shutter, light travel time, pixel integration
and the observer's rotation. The subtracted background is known.
Appendix~\ref{app:orbits} defines all numbers in the experiment.
The mean under truth $h$ is $f_t m_h$ on date $t$. Either all $f_t=1$,
or the factors are arbitrary fixed numbers in $[1,\infty)$, unknown to
the rule and allowed to differ across dates and hypotheses.

The two answers are discs of radius one arcsecond on the tangent plane,
centered at the reference and A positions on day 365. The centers are
more than $20.99$ arcseconds apart. B is within $10^{-6}$ arcsecond of A.
Let $R$ denote reporting the second disc. We require, uniformly in the
permitted light levels,
\[
 \alpha=\pr_0(R)\le .01,\qquad
 \beta_A=\pr_A(R)\ge .80,\qquad \beta_B=\pr_B(R)\ge .80 .
\]
There is no prior on the orbit. Report exactly one answer. A fixed
policy samples a list independently of the data and can apply any test
to it. An adaptive policy can use the complete past to choose a fresh
night, stop or decide. Both can use independent randomness. A budget
bounds the number of distinct nights on every path. Reading a previously
seen value again supplies no new noise. Neither policy gets a free image.
An archive makes day $+4$ before day $-52$ a legitimate choice.

\head{Two numbers per reading.}
Write $Y$ for the array after subtracting $m_0$, and set
$a=m_A-m_0$, $b=m_B-m_0$, $x=\norm{a}^2$, $y=\norm{b}^2$,
$c=a^\top b$. The scores and their covariance matrix are
\begin{equation}\label{eq:scores}
 \ell_A=a^\top Y-x/2,\qquad
 \ell_B=b^\top Y-y/2,\qquad
 G=\begin{pmatrix} x&c\\ c&y\end{pmatrix}.
\end{equation}
At the floor they are log likelihood ratios to 0. Their means start at
$(-x/2,-y/2)$ and gain the corresponding column of $G$ under A or B.
The orthogonal complement is common independent noise. It can be simulated
on demand, so the pair suffices even for adaptive decisions at the floor.
Above the floor we merely use these two statistics. Other pixels may then
carry information. Every converse allows the full arrays.

\head{Why the reversal matters.}
On days $-6,-4,-2,2,4,6,8,12$ the concatenated shifts have lengths
about $.120$ for A and $5.037$ for B. Take instead the first four
available dates and the last four. The lengths become $4.306$ and $.708$.
Even an oracle naming the hard rival leaves little information on the wrong
set of dates. A fixed policy can hedge by mixing dates. An adaptive one
can first learn which rival deserves more readings.

\head{Where the example came from.}
We constructed the orbits after exploring short-arc derivatives and
matching the two return positions over 13 displacement scales and 72
angles per scale \cite{note}. Thresholds and lists were also explored.
The final probabilities are integrals under the specified laws. No random
realization was selected for success. The frequency of this geometry in
nature is unknown. The earlier public note \cite{note} left the minimum
at five or six adaptive reads with a flux floor. We resolve this case
with a new rule that also works at the exact brightness. The value of
adaptation itself is well established \cite{nav,nj,anomaly}.

\section{A common price rules out every fixed seven}\label{sec:fixed}

For a fixed list concatenate $a,b$ over its dates and put
$X=\sum x$, $Y_*=\sum y$, $D=\sum(x+y-2c)$. Here and in the six-night
comparison, a standardized projection uses the stacked reference-subtracted
observations dotted with a concatenated unit direction. We first work at
the brightness floor.

\lemmahead{2}{two rivals, one false-alarm price}
For any $p>1$, let $\Phi,\phi$ be the standard normal distribution
function and density. Define
\[
 z_s=\sqrt{s}/2-\log(p)/\sqrt{s},\qquad
 H_p(s)=\Phi(z_s)-p\Phi(z_s-\sqrt{s}),\qquad H_p(0)=0.
\]
Any rejection rule, including a randomized one, satisfies
\begin{equation}\label{eq:price}
 \frac{\beta_A+\beta_B}{2}
 \le \frac{p\alpha}{2}+\frac{H_p(X)+H_p(Y_*)}{2}
           +\Phi(-\sqrt D/2).
\end{equation}

\noindent\textit{Proof.}
Split the rejection event according to which rival has the larger
likelihood. Under either rival, routing to the other costs at most
$\Phi(-\sqrt D/2)$ by projection along $a-b$ (split an identical pair
by a fair coin). For the part assigned to A, its probability under A
minus $p$ times its null probability is bounded by the integral of
the positive part of the density difference. The likelihood cutoff
$p$ attains this integral, giving $H_p(X)$ by one normal projection.
Indeed, under A the log ratio is normal with mean $X/2$ and variance
$X$, while under 0 its mean is $-X/2$. Repeat for B. The two null
charges sum to $p\alpha$ before averaging.\nobreak\hfill$\square$

\head{Turn the bound into a sort.}
Take $p=20$. The derivative of $H_p(s)/2$ is
$\phi(z_s)/(4\sqrt s)$. Its logarithmic derivative changes sign from
positive to negative at $2\sqrt{1+\log^2 p}-2$. Consequently a tangent
in the concave region with nonnegative intercept majorizes the entire
function. Indeed it dominates on the concave part and at zero, hence
also on the intervening convex interval. Use tangents $l_1,l_2$ at
$10.3,12.3$. Their intercepts exceed $.0632,.1288$. Sorting the
individual contributions to $D$ from smallest and largest bounds every
seven-date sum between $12.33$ and $22.33$. The last term in
\eqref{eq:price} is convex in $D>0$ by differentiation. Use its secant
$l_3$ on that interval.

Write $l_i(s)=u_i s+v_i$. Sum the seven largest of the 43 numbers
$u_1x+u_2y+u_3(x+y-2c)$ and add $\sum v_i$. The result is below
$.69025$ (Appendix~\ref{app:numbers}). Shorter lists may be padded.
Condition on the initial random seed, using the conditional size in
\eqref{eq:price}. On averaging, the charge becomes $10\alpha$.
Thus even a policy spending its entire
false-alarm allowance on a few lists obeys the same bound. The smaller
power cannot exceed the average.

\head{Eight suffice.}
On $-56,-54,-52,-48,-2,2,4,6$ reject if either standardized
projection along $a,b$ reaches $2.53,2.67$, respectively. Their lengths
exceed $3.4565,3.6260$. Summing the two null tails gives less than
$.00950$. The correct projection alone gives power above $.8229$ for
each rival. The signs in Section~\ref{sec:five} only improve these
inequalities with more light.
\section{Five readings despite unknown brightness}\label{sec:five}

A larger signal can change which image gets read next. Checking just
the signs of the final projections misses this effect. Here a common
random offset lets us order two quantities at once, the evidence for
the true rival and its lead over the other rival.

\head{The policy.}
Keep two integer scores $S=T=0$. The A list is
$(-56,-54,-52,-48,-46)$ and the B list is $(2,4,-2,6)$.
Read $-56$ first. For each of the remaining four choices take the
next unused A date if $S-T\ge 2$, otherwise the next unused B date.
After \emph{each} read, including the first, draw a fresh independent
$U$ uniform on $[0,1)$. Use the \emph{same} $U$ for both updates
\begin{equation}\label{eq:policy}
 S\gets S+\lfloor10\ell_A+U\rfloor,\qquad
 T\gets T+\lfloor10\ell_B+U\rfloor .
\end{equation}
Report the second disc after five reads if $S\ge29$ or $T\ge27$.
There is no clipping or upper exit. The scores are exact in the model.
Missing or nonfinite inputs invalidate the calculation. The first choice
ensures neither list can run out.

\par\addvspace{6bp}\begingroup
\tagpdfsetup{table/header-rows={1}}
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rcrrrl@{}}
\toprule
Day & $(\ell_A,\ell_B)$ & $U$ & $S$ & $T$ & Next action\\
\midrule
$-56$ & $(.14,.03)$    & .65 & 2  & 0  & A on equality\\
$-54$ & $(-.43,.18)$   & .50 & $-2$ & 2 & B\\
$2$   & $(.33,-.14)$   & .10 & 1 & 0 & B again\\
$4$   & $(.81,-.27)$   & .30 & 9 & $-3$ & A\\
$-52$ & $(2.02,0)$     & .70 & 29 & $-3$ & Second disc\\
\bottomrule
\end{tabular*}
\par\endgroup\addvspace{6bp}
\noindent These are invented scores for tracing the rule. On the first night,
$1.4+.65$ rounds down to 2 while $.3+.65$ rounds down to 0.

\lemmahead{3}{a shared rounding offset}
Suppose a change adds $(r,s)$ to the two inputs of the floors before
the uniform draw. If $r\ge0$ and $r\ge s$, the new pair can be coupled
to the old one so that neither the first rounded value nor the rounded
first-minus-second difference decreases. The swapped assertion also holds.

\noindent\textit{Proof.}
Use the same uniform if $s\le0$. If $s>0$, use
$U'=(U-s)\bmod 1$ for the shifted pair. It is uniform and
$U'+s=U+j$ for a nonnegative integer $j$. The second value grows
by $j$, the first by at least $j$. This coupling compares laws only.
The actual rule never uses the unknown changes.\hfill$\square$

\head{Apply the lemma.}
On all nine dates the following six inner products are positive
(the smallest exceeds $.00017$):
\[
 -a^\top m_0,\quad -b^\top m_0,\quad a^\top m_A,\quad b^\top m_B,
 \quad (a-b)^\top m_A,\quad (b-a)^\top m_B .
\]
Under 0 extra light lowers both scores with the same uniform. Under A
use Lemma 3 with $(r,s)=10(f_t-1)(a^\top m_A,b^\top m_A)$.
Under B exchange the roles. This orders increments for any \emph{given}
next date. A separate step handles changes of date.

\section{Bounds that allow the policy to switch}\label{sec:dp}
\lemmahead{4}{a lower bound on success}
Use coordinates in which the actual increment at a given action can
be coupled above a nominal increment, conditional on the past.
The three pairs used here, in order $0,A,B$, are
\[
 (-S,-T),\qquad (S,S-T),\qquad (T,T-S).
\]
Use a square of integers $[-M,M]^2$ with $M=110$. Extend any
nonnegative increasing table by zero if either coordinate is too
low, otherwise cap each coordinate at $M$. This extension is increasing.
Index separate tables by the list counts. At the end use the indicators
of $-x<29$ and $-y<27$ jointly under 0, $x\ge29$ under A, and
$x\ge27$ under B, with $(x,y)$ denoting the corresponding coordinates.
Each extension understates or equals success. A correct report by
the other score under a rival gets no credit.

At a previous step and grid point $z$, average the appropriate extended
next table at $z$ plus the \emph{nominal} increment for the policy's action.
If a capped point represents several possible actions, take the smallest
of these averages. Call the result $F(z)$. Replace it by
\[
                  V(z)=\min_{w\ge z}F(w)
\]
in the coordinatewise order. This is the greatest increasing minorant.
For the null coordinates the switching difference is $y-x$.
When $y=M$ and $y-x<2$ allow either action. Otherwise the comparison
is unambiguous. For A compare $y$ with 2, for B compare $-y$ with 2.
The very first action is prescribed.

\noindent\textit{Proof.}
Take any actual history inside or above the square and cap its coordinates
to $z$. The true current pair dominates $z$. For the action actually
taken, the increment coupling and monotonicity of the extended next
table give at least its nominal average at $z$. Minimizing over possible
actions at a cap and then over $w\ge z$ only lowers this guarantee.
Below the square zero is safe. Induction from the terminal indicators
proves the bound, without assuming that the policy's own continuation
probability is monotone.\hfill$\square$

\head{Numerical certificate.}
Appendices~\ref{app:numbers}--\ref{sec:credit} bound integration and
summation errors. The three success probabilities exceed
$.99011,.80313,.80140$. Thus the five-read policy works
uniformly for the brightness class. Independent rounding of the two
scores would require another argument. Even keeping the common offset
\emph{unchanged} in both worlds can lose the lead. Inputs $.1,.9$
at offset zero give a tie, whereas adding $.3,.2$ puts the second ahead.

\head{A shorter proof with one extra reading.}
On $-56,-54,2$, project along $a-b$ and standardize. At or above $.68$
take $-52,-48,-46$, otherwise take $-2,4,6$. Test the chosen rival on
its six dates at cutoff $2.58$. Bound size by the sum of the tails
of both potential tests before selection, $2\Phi(-2.58)<.00989$.
At the floor the signed pilot means (use the negative for B) exceed $2.0551,.9424$
and the test means exceed $3.7434,3.6093$. For each rival the correlation
is its signed pilot mean divided by its test mean. Conditional success
on the full test increases with the signed pilot. Thus simultaneous
success is at least the product of the two marginal probabilities,
$\Phi(2.0551-.68)\Phi(3.7434-2.58)$ or
$\Phi(.9424+.68)\Phi(3.6093-2.58)$, using the stated lower bounds.
Both exceed $.8034$. The signs in Section~\ref{sec:five} preserve
the bounds, since extra light can only help the right pilot choice and
its own projection, and can only reduce either null projection.

\section{Why no four-reading strategy suffices}\label{sec:lower}

Return to the floor. Pad early stops to four actions and even allow
a fresh independent copy of a night on every request. This more
informative experiment contains the original one. Let $L_A,L_B$ be
likelihood ratios relative to 0 on the entire transcript. They are
products of the nightly likelihood ratios. Random seeds have the same
law under each truth and the action kernels given the history cancel.

\lemmahead{5}{rounding for a converse}
For $0<w<1$ and $\lambda>0$ the weighted miss probability plus
the price of a false alarm satisfies
\begin{equation}\label{eq:lower}
 1-w\beta_A-(1-w)\beta_B+\lambda\alpha
 \ \ge\ \E_0\min\{\lambda,wL_A+(1-w)L_B\}.
\end{equation}
Replace each log increment by any lower quantization. Set the payoff
to zero on leaving a chosen domain. Divide by $\lambda$. A lower
bound for every policy is obtained by averaging backward under 0
and minimizing over all actions at each state.

\noindent\textit{Proof.}
For each transcript, even a randomized final decision costs at least
the smaller price inside the expectation. Downward rounding lowers
both likelihood products. Given any unrounded history and action,
the next observation under 0 has exactly that action's nominal law.
Inductively the relaxed cost is bounded below by the continuation
table at the rounded sums. Averaging it for the actual action cannot
beat the minimum over actions. This remains true after conditioning
on every unrounded pixel, provided it belongs to the past.
\hfill$\square$

\head{Numbers for this menu.}
Use $w=.525$, $\lambda=8.6$. In integer tenths take
$\lfloor10\ell_i\rfloor$ and kill the cost if either increment exceeds
180 in absolute value or either sum exceeds 220 in absolute value.
At the terminal pair $(s,t)$ use
\[
 V_0(s,t)=\min\left\{1,\frac{21e^{s/10}+19e^{t/10}}{344}\right\}.
\]
For the null increment law $K_j$ on date $j$, compute
\[
 V_{h+1}(s,t)=\min_j\sum_{u,v=-180}^{180}
     K_j(u,v)V_h(s+u,t+v),\quad h=0,1,2,3,
\]
extending $V_h$ by zero outside the box. The
normalized value at the origin exceeds $.03562$ after error allowances.
Thus at size .01 the smaller power is at most
$1+8.6(.01-.03562)<.780$. This finishes Theorem~1.
It neither identifies an optimal adaptive rule nor requires solving
for its exact power.

\head{What the improvement costs.}
Light above a known floor is different from an unknown lower limit.
The argument uses background-dominated noise independent of the signal.
Photon noise, saturation, missed visits, fitted backgrounds or shared
templates can break the comparison. A free earlier observation can
change the evidence before choosing the first night. For a
data-independent calendar, extra independent Gaussian images used
only for inference add their squared distances to $X,Y_*$ in the two
tangents, with the old split still available. This adjustment does
not cover using those images to decide which dates to read.

\section{A neighborhood and three failure tests}\label{sec:transfer}

\lemmahead{6}{how much calibration error can matter}
Change each night's whitened mean by a fixed vector, possibly different
under each truth. For at most $k$ distinct reads let $\delta^2$ bound
the sum of the $k$ largest squared changes for that truth. If an event
has probability $p$ before the change, its new probability lies between
\[
 B_{-\delta}(p)\quad\text{and}\quad B_\delta(p),
 \qquad B_u(p)=\Phi(\Phi^{-1}(p)+u),
\]
with endpoints defined by continuity. This is the Gaussian experiment
case of adaptive composition~\cite{smith}.

\noindent\textit{Proof.}
Simulate the transcript from one $N(h\delta,1)$ draw, with $h=0,1$
indexing old and new worlds. Given the past, let the unused draw have
mean $hD$ and unit variance. For a requested shift of length $d\le D$,
rotate this draw and a fresh independent standard normal into independent
normals with means $hd$ and $h\sqrt{D^2-d^2}$. Use the first along
the shift, adding the old mean and fresh orthogonal noise, and keep
the second. If $D=0$ use fresh noise. Induct and apply the normal
likelihood-ratio test to the original scalar.\hfill$\square$

\noindent With exact light, both minima survive $\delta=.006$ on the
top eight. Use the older five-night rule below with size below $.00981$
and power above $.80170$. Transferred bounds give size below $.009969$
and power above $.80002$. The eight-night test still exceeds $.818$
at size below $.00966$. For the converses allow the old size to rise
to $B_\delta(.01)$, add $10$ or $8.6$ times this increase to $.79025$
or $.780$, then apply $B_\delta$ to the resulting power. The ceilings
stay below $.794$ and $.784$.

For the brightness class use $\delta=.004$ on the \emph{floor images}.
Each signed product in Section~\ref{sec:five}, divided by the contrast
norm, exceeds $.006$. Thus even the changed floor images $m'_h$
have the required signs. Compare $f_t m'_h$ to
$m_h+(f_t-1)m'_h$. The latter has the favorable increments of
Lemma~3, and only $m'_h-m_h$ remains to transfer. The new size is below
$.009997$ and power above $.80028$. Apply the converses at the changed
floor. Appendices~\ref{app:orbits}--\ref{app:numbers} give continuous
families in all six initial coordinates with these guarantees.

\head{A rule that breaks.}
The original five-night rule \cite{note} uses both lists, starts on A,
chooses A for $S\ge T$, uses $U=1/2$ in \eqref{eq:policy}, and ends at
$S\ge31$ or $T\ge26$. It returns the reference at once on either
absolute increment above 180 or sum above 220. Hold this rule fixed.
\par\addvspace{6bp}\begingroup
\tagpdfsetup{table/header-rows={1}}
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lcc@{}}
\toprule
Change & False alarms above & A power below\\
\midrule
Dimming by .01 magnitude (factor $10^{-.004}$) & .01022 & .79724\\
True shutter nodes 15 seconds earlier & .01012 & .79845\\
Remove $-56$, append $-44$ to A & .01040 & .76315\\
\bottomrule
\end{tabular*}
\par\endgroup\addvspace{6bp}
\noindent Dimming also puts B below $.79731$. Missing reference light
can favor a rival. The last case uses the correct model for the new
dates. None rules out a redesigned policy.
\appendix
\section{A complete specification of the images}\label{app:orbits}

Time is in uniform days. Let $k=.01720209895$,
$s=\pi/648000$ and $c_* = 299792.458\cdot86400/149597870.7$ in au
and day units. In ecliptic axes let $n_*$ point toward longitude
$8^\circ$, latitude $5^\circ$, and let the columns of $E$ be its
east and north unit vectors. In order $0,A,B$ the rows below give
exact offsets $p$ (arcseconds), rates $g$ (arcseconds per day),
geocentric range $d$ (au) and dimensionless radial coefficient $w$.
\par\addvspace{6bp}\begingroup\small
\tagpdfsetup{table/header-rows={1}}
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrr@{}}
\toprule
Input & 0 & A & B\\
\midrule
$p_1$ & 4.409999999999869 & 4.421798570624447 & 5.71480678786404\\
$p_2$ & $-3.779999999999994$ & $-3.7893742597500015$ & $-3.7669114125791454$\\
$g_1$ & $-74.508$ & $-74.50570951820632$ & $-74.50686027412317$\\
$g_2$ & 1.701 & 1.7051262006384442 & 1.7045798698640848\\
$d$ & 39.25 & 39.23921971992755 & 39.244052196698824\\
$w$ & .14 & .059668812089352555 & .03678471711721598\\
\bottomrule
\end{tabular*}
\par\endgroup\addvspace{6bp}
\noindent Set $q=n_*+sEp$, $n=q/\norm q$, $O=(1,0,0)$, $V=(0,k,0)$.
At emission for geocentric reception at zero, set
\[
 r_0=O+dn,\qquad
 v_0=(I-nn^\top)(V+dsEg/\norm q)+wnk/\sqrt{\norm{r_0}} .
\]
Propagate $\ddot r=-k^2r/\norm r^3$. At reception $t$, put
$\psi=(2\pi+k)t$, $b=33^\circ$, $i=23.44^\circ$,
$R=6371/149597870.7$ and take the observer at
\[
 o(t)=(\cos kt,\sin kt,0)+R\,R_x(-i)
 (\cos b\cos\psi,\cos b\sin\psi,\sin b)^\top ,
\]
where $R_x$ denotes right-handed rotation. Solve
$u=t+(d-\norm{r(u)-o(t)})/c_*$ and set $z=r(u)-o(t)$.
Project to $E^\top z/(s\,n_*^\top z)$.
The day-365 positions are approximately $(5488.5472,215.9596)$
and $(5509.4673,217.7899)$ for 0 and both rivals, respectively.

The available days are the following 43 integers.
\[
\begin{gathered}
 -56,-54,-52,-48,-46,-44,-42,-38,-36,-34,-32,-28,-26,-24,-22,-18,\\
 -6,-4,-2,2,4,6,8,12,14,16,18,22,24,26,28,32,34,36,38,42,44,46,48,52,54,56,58 .
\end{gathered}
\]
Average three images at offsets $-10,0,10$ seconds. Integrate a
circular Gaussian with $\sigma=2/\sqrt{8\log2}$ arcseconds over
unit pixels centered at integer coordinates. Keep the same $13$ by
$13$ square at all three nodes of a given orbit and date, centered
by rounding the mean position to the nearest integer on each axis
(half up). Elsewhere the signal is zero. Observe the same field
under every truth, padding with independent noise as needed. Multiply
by $5\cdot10^{-.4}/\sum_{j=-6}^6 p_j^2$, where $p_j$ is the mass of
a centered one-dimensional Gaussian of this width in pixel $j$.
This models magnitude 21.4 with a five-unit point at 20.4.

\head{A physical neighborhood.}
Move each $r_0,v_0$ in Euclidean balls of radii $10^{-8}$ au
and $10^{-10}$ au/day, resetting $d=\norm{r_0-O}$. Allow an additional
relative change of either sign up to $10^{-4}$ in each floor flux.
The changed orbits are still prograde ellipses, with initial radii
between 40 and 41 au, eccentricities below $.25$ and perihelia
above 37 au. Interval checks use energy and angular momentum.

\section{Geometric errors and the short bounds}\label{app:numbers}

\head{From initial states to images.}
The speed on any such ellipse is below $.0041$ au/day. For lengths
above 37 au the force has Lipschitz constant $L=2k^2/37^3$.
For two radial vectors expand squared distance as squared radial
difference plus the product of radii times squared distance between
unit directions. Apply this identity also to the inverse-square
force. Over elapsed times of absolute value at most $T$, integrating
twice bounds the maximum separation by
\[
 M_T=\frac{10^{-8}+10^{-10}T}{1-LT^2/2}.
\]
For each shutter take $T=61$, for the return take 366. These bounds
include the light-time correction, whose magnitude is below one day
by the orbital size and observer radius. At two corresponding emission
times the separation is at most
$(M_T+.0041\cdot10^{-8}/c_*)/(1-.0041/c_*)$ by the reverse triangle
inequality. The initial projection depth exceeds 39 au, with transverse
offset below $.01$ au. Motion and observer change cost at most
$366\cdot .0041+2.001$ au. The projection derivative norm on the
joining segment is below $6100$ arcseconds/au, since depth exceeds
35 and transverse norm is below 3.52 au. Hence the shifts stay below
$.0001$ arcsecond in the archive and $.0003$ at return. Both prescribed
discs still give the right answers.

A unit Gaussian image translated by $h$ changes in integrated absolute
difference by at most $\sqrt{2/\pi}\norm h/\sigma$ by integrating the
directional derivative. Pixel binning cannot increase this. Truncation
loses below $10^{-10}$ per image, even across a rounding boundary.
Indeed the three nodes span less than $.04$ arcsecond by the projection
bound and relative speed below $.023$ au/day, leaving at least 5.9
arcseconds to each outer edge. Apply the four normal tails. The flux
scale is below 6.5, hence each floor vector changes in Euclidean norm
by less than $6.5(.0001+.0001+2\cdot10^{-10})<.0014$.
Multiplication by $\sqrt8$ gives less than $.004$. A population may
include any or all of the three neighborhoods. The lower bounds require
a triple, one member of each, with floor light allowed. This small
radius illustrates stability, with no claim of instrumental tolerance.

\head{Computational inputs.}
The check uses intervals with endpoints in $10^{-38}\mathbb Z$.
Multiplication, division and integer square roots round out.
Machin's formula and the series for $\operatorname{atanh}$ enclose
$\pi,\log2,\log20$. Integer powers bracket the flux roots.
For semimajor axis $a_*$, radius $r=\norm{r_0}$ and
$\nu=k/a_*^{3/2}$, the eccentric-anomaly increment $D$ solves
\[
 D-(1-r/a_*)\sin D+\frac{r_0^\top v_0}{k\sqrt{a_*}}(1-\cos D)=\nu u .
\]
The coefficients on $r_0,v_0$ are $1-a_*(1-\cos D)/r$ and
$u-(D-\sin D)/\nu$. Twice each residual bounds its root error
for both Kepler and light time, since both derivatives exceed $.75$.
Trigonometric terms through degrees 60 and 61 at arguments below four
in absolute value cost less than $10^{-38}$ in remainder. The check
encloses stamp choices, pixel integrals, all Gram entries, signs and
changed means. The seven-date $D$ of Section~\ref{sec:fixed} ranges
from $12.34279$ to $22.31113$ with outward rounding. Sorting upper
endpoints of the 43 support weights gives a total bound including
size below $.790243$. The slopes are about $.024808,.018978,-.003050$.

\section{Certifying the probability sums}\label{app:integer}

\head{One rounded increment.}
Write the score variances as $a\ge b$, swapping axes if needed, with
covariance $c$ and correlation $\rho$. Direct checks give $a\ge .6$,
$\rho^2\le .5$ and smallest eigenvalue above $.00025$. Integrate the
standardized first coordinate over four panels per tenth-wide bin.
At each of three Gauss nodes per panel, use conditional normal CDF
differences. At first score $u$, for means $m,n$ the conditional mean
is $n+c(u-m)/a$ and variance $b-c^2/a$. Use edges at half
tenths for nearest rounding and integer tenths for flooring.
For a panel of standardized width $h$, $h/\sqrt{1-\rho^2}<.046$.

For any grid payoff in $[0,1]$, on each panel expand the joint
density in its first coordinate about the midpoint to degree five.
The payoff on that panel depends only on the second coordinate. The
integral and positive quadrature of the remainder together cost at most
$h^6/1920$ times the integral of the absolute sixth derivative on the
panel, by the integral remainder and radius $h/2$. Summing panels and
conditioning instead on the second coordinate bounds the total by
$.046^6\sqrt{6!}/1920<1.4\cdot10^{-10}$. Here the $L^1$ norm of
the $j$th derivative of a standard normal density is at most $\sqrt{j!}$
by Hermite orthogonality and Cauchy--Schwarz. Indeed the derivative
is the density times a signed Hermite polynomial of squared Gaussian
norm $j!$. This argument controls the entire weighted sum at once.

\head{Common offset.}
Averaging over $U$ in \eqref{eq:policy} is equivalent to adding the
same uniform shift on $[-.05,.05]$ to both unrounded scores before
nearest rounding. Integrate this scalar shift with 20-point Gauss--Legendre
quadrature. On rescaling the integral to $[0,1]$, its mean direction
has whitened norm bounded by $.1\sqrt{2/.00025}<9$. Differentiating
the density, the derivative of order $2n$ of any such average with
a fixed bounded payoff is bounded by $9^{2n}\sqrt{(2n)!}$.
The Gauss remainder at $n=20$ is therefore at most
\[
 \frac{9^{2n}(n!)^4}{(2n+1)((2n)!)^{5/2}}<10^{-9}.
\]
Bracket all distinct roots by integer signs of the Legendre polynomial.
On $[0,1]$ the transformed weight for root $x$ on $[-1,1]$ is
$(1-x^2)/(nP_{n-1}(x))^2$. Use lower endpoints for positive weights.
For each node map the resulting indices into the two coordinates
for the current truth by the integer maps in Lemma~4. Keep only
increments with both original and transformed indices in $[-180,180]$.
This is an omission in a lower sum, never an exit in the policy.

\head{Integer evaluation.}
For the orbit integral, anchor the normal CDF every $1/8$ from zero.
With density coefficients $c_0=\phi(a),c_1=-ac_0$ at an anchor,
$jc_j=-ac_{j-1}-c_{j-2}$. Integrate 24 terms. The remainder per step
is below $10^{-34}$ since $\sup|\phi^{(24)}|\le23!!/\sqrt{2\pi}$
by the normal Fourier integral. Use symmetry and the nearest anchor.
For fast conditional evaluations take $Q=10^{10}$ and anchor at
hundredths to 8. Evaluate degree five for density and CDF with
fixed-point Horner arithmetic. The sixth derivatives are below ten
in absolute value by the same Fourier bound. Taylor and tail clipping
cost under $.001/Q$ each. Density anchors use integer powers of
enclosed exponentials at $-1/128$ and $-1/20000$, with 20 and 12
Taylor terms respectively.

\section{Audit trail and limits}\label{sec:credit}

Each standardized argument is affine in at most two bin indices
of absolute value at most 181. Flooring its coefficients in units of
$10^{-14}$ with error below two units each, then flooring the result
in units of $1/Q$, costs below $1.08/Q$. Both functions are
1-Lipschitz. Horner coefficient errors are below $2/Q$, each
multiplication loses less than $1/Q$ and the local argument is at most
$.01$. Thus $6/Q$ suffices per evaluation. Subtract six units from
the density and twelve from each CDF difference, cutting negatives
to zero. All retained masses are lower bounds for the positive
quadrature sums. Ranges are checked. Horner products are bounded by
$2Q^2/100$ and accumulating a cell costs less than $.06Q^2<2^{63}$.
Discarding extra cells on a floating estimate can only reduce the sum.

\head{Propagation.}
Use $10^{12}$ units for probability and $10^8$ for values, flooring
products after summation. Zero-pad to the full convolution width.
Pack nonnegative integers as digits in base $10^{21}$. The reversed
kernel gives correlation by integer multiplication. No carry is
possible because each coefficient is at most $10^{20}$. Extend the
high edges for Lemma 4 before correlation. For its lower bounds,
omitted mass and floors cannot inflate success. Subtract $10^{-8}$
per step for both quadratures. The three computed integers before
this allowance are $99011695,80313875,80141219$.
For the original policy and converse, retained mass exceeds
$1-3\cdot10^{-7}$ in every kernel. Applying the same quadrature
bound to a payoff and its complement covers both error directions,
including all discarded cells. Allow $4\cdot10^{-7}$ per step
including flooring of the value. Suprema, minima and probability
averages are nonexpansive in maximum norm. The four-read calculation
starts with a lower enclosure using a Taylor bound for $e^{.1}$.
Its successive origin values in the same units are
$10082297,7578560,5268686,3562708$.

\head{Independent check.}
The \paperrepo{} include the exact inputs and a claim index. A separate
implementation integrates the force equation, brackets light time, uses
the bivariate normal correlation integral \cite{plackett} and Fourier
convolutions, propagates the original rule forward and bounds failure
for the new rule. The three latter success calculations agree within
$.000002$. These comparisons test implementation error. The inequalities
use the interval and integer arguments above, assuming correct execution
of the arithmetic and array operations. No simulation or machine-checked
formal proof is claimed.

\head{Interpretation.}
If reading all images is cheap, the saving may have little practical
value. Three known orbits are a substantial gift. More alternatives,
different costs, a fitted response, or a discovery search would need a
new analysis. No survey images or object records enter this experiment.

\section{Relation to earlier work}\label{app:prior}

Finite gains are known. Harrow et al.\ \cite{harrow} give classical
examples with two channel uses and equal prior odds. Sadahiro
\cite{sadahiro} locates the first gain at three readings for a family
of priors in a two-sensor problem. Here the dates cannot be repeated,
both rivals imply the same answer and each has its own power requirement.
The original note \cite{note} settles the two minima for exact light.
Lemmas 3--4 settle the brightness-floor case using a coupled rounding
and an increasing lower bound even when the policy value need not be
monotone. Compare the distinct uses in \cite{suresh,jiang}.

See \cite{nav,nj} on adaptive gains and stopping, \cite{knm,anomaly}
on fixed-horizon verification, and \cite{desh,vij,vera} on sequential
composite testing, exponents and finite error bounds. The astronomical
motivation comes from recovery timing \cite{bk}, adaptive design
\cite{loredo,hees}, stacking losses \cite{ger} and competing links
\cite{han}. We make no priority claim.

\section*{Contributions and review}
\addcontentsline{toc}{section}{Contributions and review}\label{sec:review}
Chris Hadad directed the research, selected the questions with input
from Codex, set the constraints, commissioned the paper and reviewed
the work and manuscript. OpenAI Codex, primarily GPT-6.3 Astra,
developed the constructions, proofs, software, numerical checks and
figure, and wrote and typeset the manuscript. Other Codex instances
contributed an early geometric analysis and internal critical review.
These checks can share errors. No independent human validation or peer
review is claimed. This preprint awaits review by outside researchers
and may be revised.

\begingroup\fontsize{10.1bp}{11.85bp}\selectfont
\pdfbookmark[1]{References}{references}
\patchcmd{\thebibliography}{\section*{\refname}}{\section*{References}}{}{}

\endgroup
\end{document}